\RequirePackage{fix-cm}
\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb}

\usepackage[scaled=.93]{helvet}
\usepackage{microtype}
\usepackage[left=25.5mm,right=25.5mm,top=24.5mm,bottom=24mm,headheight=22pt,headsep=18pt,footskip=31pt]{geometry}
\usepackage{booktabs,array,tabularx,fancyhdr,tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage{hyperref}
\definecolor{ink}{HTML}{182638}
\definecolor{blue}{HTML}{00655F}
\definecolor{accent}{HTML}{914217}
\definecolor{slate}{HTML}{46596A}
\definecolor{rulecol}{HTML}{ADBBC6}
\definecolor{wash}{HTML}{E9F5F2}
\hypersetup{colorlinks=true,linkcolor=blue,urlcolor=blue,citecolor=blue,
pdftitle={Compatibility Theory of Mathematical Structures: Can One Witness Explain Every Observation?},pdfauthor={Yangcheng Li},
pdfsubject={A research survey of the monograph, v148},
pdfkeywords={Projection closure, subdirect products, join trees, integral witnesses, test designs},
pdfdisplaydoctitle=true,bookmarksopen=true,pdfstartview=FitH}
\newcommand{\site}{https://liyc-math.github.io/compatibility.html?edition=r000001-8f03010a9546}
\newcommand{\ed}{https://liyc-math.github.io/compatibility/w001}
\newcommand{\vol}[3]{\href{\ed/volume-#1.pdf\#page=#2}{#3}}
\newcommand{\bk}[2]{\href{\ed/monograph.pdf\#page=#1}{#2}}
\newcommand{\ov}[2]{\href{\ed/overview.pdf\#page=#1}{#2}}
\newcommand{\gd}[2]{\href{\ed/guide.pdf\#page=#1}{#2}}
\makeatletter
\renewcommand{\@biblabel}[1]{\sffamily\bfseries\color{accent}[#1]}
\makeatother
\newcommand{\pg}[2]{\hyperlink{sec-#1}{#2}}
\newcommand{\atp}[1]{\pg{#1}{p.~\pageref*{p-#1}}}
\newcommand{\smalltype}{\sffamily\fontsize{9.4}{11.9}\selectfont}
\newcommand{\caps}[1]{{\sffamily\bfseries\fontsize{9}{11}\selectfont\textls[82]{#1}}}
\newcommand{\head}[3]{\clearpage\pdfbookmark[0]{#2}{#1}\hypertarget{sec-#1}{}\label{p-#1}%
 {\color{accent}\caps{#3}\par}\vspace{2pt}%
 {\color{ink}\fontsize{20.4}{23.9}\selectfont\bfseries #2\par}\vspace{3pt}}
\newcommand{\sub}[1]{\par\addvspace{9pt}{\sffamily\bfseries\fontsize{12.9}{15.5}\selectfont\color{blue}#1\par}\nobreak\vspace{-1pt}}
\newcommand{\foot}[1]{\par\vfill\noindent{\color{rulecol}\rule{\linewidth}{.5pt}}\par\nobreak\vspace{-2.8pt}{\smalltype\color{slate}#1\par}}
\newcommand{\key}[1]{\par\addvspace{6pt}\begingroup\setlength{\fboxsep}{9pt}
\noindent\colorbox{wash}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\color{ink}\fontsize{11.1}{14.5}\selectfont #1}}\par\endgroup\addvspace{6pt}}
\newcommand{\sep}{\enspace{\color{rulecol}\textbar}\enspace}

\newcommand{\smalltab}{\smalltype\renewcommand{\arraystretch}{1.26}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\renewcommand{\headrule}{\hbox to\headwidth{\color{rulecol}\leaders\hrule height .48pt\hfill}}
\AtBeginDocument{\color{ink}\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}\setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{4pt}}
\title{Compatibility Theory of Mathematical Structures: Can One Witness Explain Every Observation?}
\author{Yangcheng Li}
\date{2 January 2027}
\renewenvironment{abstract}{\par\noindent\textbf{Abstract.}\enspace\ignorespaces}{\par}
\begin{document}
\pdfbookmark[0]{Title and abstract}{start}\hypertarget{sec-start}{}\label{p-start}
{\fontsize{25.6}{28.4}\selectfont\bfseries Compatibility Theory of\\Mathematical Structures\par}
{\sffamily\bfseries\fontsize{14}{17}\selectfont\color{blue}Can One Witness Explain Every Observation?\par}
\vspace{2pt}
{\sffamily\bfseries\fontsize{12.3}{14.6}\selectfont Yangcheng Li\par}
\vspace{-4.5pt}
{\sffamily\fontsize{10}{12}\selectfont\color{slate}School of Mathematical Sciences, South China Normal University\enspace$\cdot$\enspace\href{mailto:liyc@m.scnu.edu.cn}{liyc@m.scnu.edu.cn}\par}
\vspace{3pt}

\begin{abstract}
When does agreement with every local observation force a proposed record to belong to a relation? We compare three ways of supplying evidence for membership. Each test may choose its own row, all tests may use one row, or they may share one vector of coefficients on the rows. For subdirect subgroups of powers of a nontrivial finite group, separate pair tests always suffice precisely when every composition factor is nonabelian. With shared integral coefficients, the least uniform test order for finite nilpotent groups of class at most $c\ge1$ is the largest prime power at most $c$, with value one for $c=1$. A six-row calculation shows why checking all prime fields can still miss an integral obstruction.
\end{abstract}

\sub{Six possible records}
The first row is zero. Each remaining row has a single zero, in the position indicated by its index. Consider a seventh record $x$.
\begin{center}
\begin{tikzpicture}[x=.63cm,y=.43cm,font=\sffamily\small]
\fill[wash,rounded corners=3pt] (-1.05,.52) rectangle (4.57,-5.51);
\foreach \i in {0,...,5}{
 \node[text=blue] at (-.53,-\i) {$r_{\i}$};
 \foreach \j in {1,...,5}{\pgfmathtruncatemacro{\v}{(\i==0 || \i==\j)?0:1}
 \node at (\j-.85,-\i) {\v};}}
\draw[rulecol,thick] (5.3,.28)--(5.3,-5.27);
\node[anchor=west,text=accent,font=\sffamily\small\bfseries] at (6.05,-.20){Proposed record};
\foreach \j/\v in {1/1,2/1,3/0,4/0,5/0}
\node[text=blue,font=\sffamily\large\bfseries] at (5.43+\j,-1.73){\v};
\node[anchor=west,align=left] at (6.05,-4.03){Every pair occurs in the table.\\No row gives all five entries.};
\end{tikzpicture}
\end{center}
\key{For positions $1,2$ use $r_3$. For $2,3$ use the same row. For $3,4$ use $r_0$. Each pair passes when we can change rows. Can one choice of weights give the proposed pattern weight one and every other pattern weight zero on each pair?}

For single positions a common choice exists over every field. For pairs it fails over every field. A second record, $11111$, survives even the four-position tests if they can use different rows. Both claims are proved on \atp{six}.

{\smalltype\color{slate}\textbf{Keywords}\enspace Projection closure, subdirect products, join trees, integral witnesses, test designs.\par
\textbf{Mathematics Subject Classification (2020)}\enspace Primary 08A02. Secondary 20E07, 20D15.\par}
\foot{\textbf{Scope}\enspace Selected results from the eight volumes of \href{\site}{web edition w001} \cite{Book}. See the \pg{map}{reading paths} and \pg{atlas}{source guide}.}

\fontsize{11.65}{14.45}\selectfont
\head{map}{What is the observer trying to recover?}{01\quad RESEARCH PROGRAM}
Suppose a laboratory releases two lists, one of measured temperatures and one of measured pressures. Both lists may be complete even when a proposed temperature and pressure were never recorded together. A third list of paired readings would settle the question. When does the structure of the source already force the answer?

\sub{Three questions about the same data}
Let $X$ be the set of candidates and $q_j:X\to Y_j$ the observations. A source $R\subseteq X$ gives a report $O(R)=(q_j(R))_j$. For an arbitrary report $D=(D_j)_j$ define
\[
 J(D)=\{x\in X:q_j(x)\in D_j\ \text{for every }j\}.
\]
Componentwise inclusion gives $O(R)\subseteq D$ exactly when $R\subseteq J(D)$. Thus $J(D)$ is the largest source consistent with the permitted values.

\textbf{Extension.} Does any source produce precisely these reports? This is equivalent to $O(J(D))=D$. If any source produces $D$, it lies in $J(D)$ and supplies every required value.

\textbf{Exactness.} Starting with a given $R$, does $J(O(R))=R$? This asks whether the reconstruction introduces extra candidates.

\textbf{Identification.} Among allowed sources, is $R$ the only one giving its reports? Even an exact source may have a proper subset producing the same lists. The full five-bit cube and the six rows on \atp{start} give identical pair reports.

\key{The project asks for quantitative answers. How large must each observation be, how many observations are necessary, and what does an example of failure cost? These minima need not be achieved by the same construction.}

\sub{Reading paths}
\begingroup\smalltab
\begin{tabularx}{\linewidth}{@{}p{.19\linewidth}Yl@{}}
\toprule \textbf{Starting point}&\textbf{Question}&\textbf{Pages}\\\midrule
Local data&Which quantifiers and equations matter?&\pg{rules}{3}--\pg{dual}{5}\\
Groups&How do local tests interact with symmetry?&\pg{powers}{6}--\pg{blockers}{10}\\
Geometry&What remains after recovering the points?&\pg{branches}{11}--\pg{gluing}{14}\\
Arithmetic&How much precision does one witness require?&\pg{lattice}{15}--\pg{frontier}{22}\\
\bottomrule
\end{tabularx}\par\endgroup
\foot{\textbf{Volume I}\enspace \bk{15}{Theorem 1.1 and Proposition 1.2}. For a class of admissible sources, identification means uniqueness within that class. The largest unrestricted source need not belong to it.}

\head{rules}{What must the witnesses share?}{02\quad THREE RULES}
Write $X=\prod_{i=1}^m X_i$ and let $R$ be nonempty. A design $\Delta$ consists of nonempty coordinate sets $J$ to inspect. We assume that the tests cover the coordinates. Write $x_J$ for a restriction and $R_J$ for a projection.

\sub{One row or a new row for each test}
\[
\begin{aligned}
 x\in S_\Delta R &\iff \exists r\in R\ \ \forall J\in\Delta,\quad r_J=x_J,\\
 x\in C_\Delta R &\iff \forall J\in\Delta\ \ \exists r\in R,\quad r_J=x_J .
\end{aligned}
\]
The cover gives $S_\Delta R=R$. For the design of all tests of size at most $k$, write $R^{[k]}$ for the second set and $\kappa(R)$ for the first $k\ge1$ with $R^{[k]}=R$. A test already enforces every smaller test it contains.

\sub{One vector of coefficients}
Over a nonzero commutative ring $A$ with identity, allow weights $u_r\in A$ of finite support on $R$. Require a single choice that satisfies every equation
\[
 \sum_{\substack{r\in R\\r_J=y}}u_r=
 \begin{cases}1&y=x_J,\\0&y\ne x_J,\end{cases}
 \qquad J\in\Delta,\quad y\in X_J .
\]
Call the resulting set $T_{\Delta,A}R$. The equations prescribe the full distribution on each test. Matching the mean of a numerical observation would impose fewer conditions in general. Summing over $y$ gives total mass one.

\key{$S_\Delta R\subseteq T_{\Delta,A}R\subseteq C_\Delta R$. A matching row supplies unit mass. Conversely a target fibre of mass one must contain a row.}

Over the reals, if all weights must also be nonnegative, any row of positive weight agrees on every test. Cancellation is precisely what allows this rule to accept more points. For two observations, a path of odd length between their target values in the bipartite incidence graph supplies alternating weights $1,-1,\ldots,1$, even if no edge joins the targets directly.

\foot{\textbf{Volume I}\enspace \bk{16}{Proposition 1.3}, the \bk{17}{two-observation calculation} and \bk{21}{Section 2.1}. The graph has one edge for each row, joining its two observed values.}

\head{six}{What can all prime fields miss?}{03\quad A COMPLETE CALCULATION}
Return to the six records on \atp{start}. For any two positions the patterns $00,01,10,11$ occur in the zero row, the two rows with a zero in the pair, and any row with its zero outside. Hence $R^{[2]}$ is the full cube. Any record with one to three ones has a triple of type $100$, absent from $R$. But $11111$ passes every proper test. Put the zero of $r_i$ outside that test. Thus $R^{[3]}=R^{[4]}=R\cup\{11111\}$ and $\kappa(R)=5$.

\sub{Use only one position at a time}
Let $u_i$ be the weight of $r_i$, put $s=\sum_{i=1}^5 u_i$, and let $h$ be the number of ones in $x$. The total weight on rows with a one at $i$ is $s-u_i$. Consequently
\[
 s-u_i=x_i,\qquad 4s=h,\qquad u_0=1-s .
\]
Conversely a solution of $4s=h$ determines all six weights by these formulas. The zero fibres are then correct by normalization. The entire test reduces to membership of $h$ in the ideal $4A$.

\begingroup\smalltab
\begin{tabularx}{\linewidth}{@{}Ylrr@{}}
\toprule \textbf{Ring $A$}&\textbf{Accepted weights $h$}&\textbf{Records}&\textbf{Extra}\\\midrule
$\mathbb Q$ or any odd prime field&$0,1,2,3,4,5$&32&26\\
$\mathbb F_2$&$0,2,4$&16&10\\
$\mathbb Z/4\mathbb Z$ or $\mathbb Z$&$0,4$&6&0\\
\bottomrule
\end{tabularx}\par\endgroup

\key{For $x=11000$ the equation is $4s=2$. Every prime field permits a solution. Over $\mathbb Q$ take $(u_0,\ldots,u_5)=\tfrac12(1,-1,-1,1,1,1)$. Over $\mathbb F_2$ take $(1,1,1,0,0,0)$. Modulo four the equation fails, excluding an integral witness.}

\sub{What if pairs must use the same weights?}
For $1\le h\le3$ choose distinct $i,j,k$ with $x_i=1$ and $x_j=x_k=0$. On $(i,j)$ the fibre $10$ consists of $r_j$ alone, forcing $u_j=1$. On $(k,j)$ the same fibre again consists of $r_j$ alone, now forcing $u_j=0$. For $11111$, the nontarget fibres $10$ force every $u_j=0$ for $j>0$. The fibre $00$ forces $u_0=0$, violating normalization. A common witness on pairs therefore recovers $R$ over every allowed ring.

\foot{\textbf{Worked example}\enspace Compare the general \bk{17}{integral criterion in Theorem 1.4}. The number of inspected coordinates and the coefficient ring can compensate for each other in this example.}

\head{dual}{Which linear equations are missing?}{04\quad DUALITY}
Now assume that the rows themselves form a linear subspace $H\le V=\bigoplus_{i=1}^m V_i$ over a field $K$, with finite-dimensional blocks. Return to separate witnesses. The question is whether the observer can generate every equation on $H$ from equations on the permitted coordinates.

\sub{Projection on rows, support on equations}
Let $W=H^\perp\subseteq V^*$ be the annihilator. Write
\[
 W_J=\{w\in W:w|_{V_i}=0\text{ for }i\notin J\},
 \qquad W_\Delta=\sum_{J\in\Delta}W_J .
\]
A functional on $V_J$ vanishes on the projection $H_J$ exactly when its extension by zero belongs to $W_J$. A point therefore passes the test on $J$ precisely when every member of $W_J$ vanishes on it. Intersecting the tests gives
\[
 C_\Delta H=W_\Delta^\perp,\qquad
 (C_\Delta H/H)^*\simeq W/W_\Delta .
\]
Indeed, restrict $w\in W$ to the enlarged space. The restriction map has kernel $W_\Delta$, and every functional on the quotient lifts to one on $C_\Delta H$ that extends to $V$.

\key{The increase in dimension equals the number of independent equations still missing. For uniform tests, $\kappa(H)$ is the least $k$ for which $W$ has a basis supported on at most $k$ blocks per vector.}

\sub{One equation can require all positions}
Consider $H=\{x\in\mathbb F_2^m:\sum_i x_i=0\}$ with $m\ge2$. A missing bit can correct any parity, so $H^{[m-1]}$ is the full cube. Dually the unique nonzero equation has support $m$. The defect is only one dimension, yet the first exact order is $m$.

With a common integral witness the very same parity relation is already exact at order one. Push the singleton weights into $\mathbb F_2$ and take the weighted sum of the source rows. Every coordinate equals its proposed bit, and the sum belongs to $H$. This argument works for every binary subspace.

This calculation uses addition in the source. In the next question the source is a subgroup of a direct power, and the group may be noncommutative. Which fixed groups still admit an obstruction like parity in arbitrarily large powers?

\foot{\textbf{Volume I}\enspace \bk{27}{Theorem 3.1}. The coefficients on \atp{six} belong to a free module on the rows, even when the set of rows has no linear structure.}

\head{powers}{When do pairs suffice in every power?}{05\quad FINITE GROUPS}
Fix a nontrivial finite group $G$. A subgroup $H\le G^m$ is \emph{subdirect} if each coordinate map is onto. Let $\kappa(H)$ be the least positive $k$ with $H^{[k]}=H$. Taking the supremum over all lengths and all such subgroups gives
\[
 \sup_{m,H}\kappa(H)=
 \begin{cases}
 2&\text{if all composition factors of $G$ are nonabelian},\\
 \infty&\text{if even one is abelian}.
 \end{cases}
\]

\sub{Why pairs can force a common row}
In the first case $H$ inherits the composition factor condition. Project away the last coordinate. The kernel is isomorphic to a normal subgroup of $G$ by subdirectness, and induction handles the image. Every normal subgroup of $H$ is therefore perfect, so for normal $A,B$,
\[
 A\cap B=[A\cap B,A\cap B]\le [A,B]\le A\cap B.
\]
Thus intersection distributes over products by the identity $[A,BC]=[A,B][A,C]$ for normal subgroups. The dual distributive law follows as well.

Rows with a prescribed value at $i$ form a coset $h_iN_i$ in $H$, where $N_i$ is the coordinate kernel. Suppose $h$ matches the first $j-1$ entries. Pairwise consistency gives
\[
 h^{-1}h_j\in\bigcap_{i<j}N_iN_j
     =\Big(\bigcap_{i<j}N_i\Big)N_j .
\]
Multiplying $h$ by the first factor of this decomposition extends the match. The diagonal in $G^2$ shows that two can be necessary.

\sub{How an abelian factor hides}
In the second case, refine a chief series of $G$ to a composition series. Each chief factor is a direct product of isomorphic simple groups. The abelian composition factor must therefore come from a nonzero elementary abelian normal subgroup $A$ of some quotient $E$. Fix representatives $s(q)$ for $q\in E/A$. On $2r$ entries $a_i s(q)$ with common $q$, impose $\sum_i(-1)^i a_i=0$ in $A$. Multiplication contributes the same error $s(q)s(q')s(qq')^{-1}$ at each position, so the errors cancel. Pull the subgroup back to $G^{2r}$. A row with exactly one nonzero $a_i$ fails the equation. On any proper projection a missing entry absorbs the discrepancy, giving order $2r$.

\foot{\textbf{Volume I}\enspace \bk{31}{Theorem 4.1} and the \bk{32}{weighted construction}. For an odd-order abelian composition factor, weights $1,1,-2$ together with opposite pairs also give every odd length at least three.}

\head{rounds}{Which tests can run together?}{06\quad PRIMITIVE ROUNDS}
Start at the pair closure $P=H^{[2]}$ of a subdirect subgroup of a finite product of finite groups. At $H\le X\le P$, a primitive cut is a maximal proper subgroup of $X$ containing $H$. Intersect any number of cuts in one round, judging maximality in the same starting group $X$. Write $d$ for the fewest rounds to reach $H$ and $t$ for the minimum using only cuts
\[
             X\cap\pi_J^{-1}(\pi_J H)
\]
from allowed sets $J$. Set $t=\infty$ if no coordinate schedule succeeds.

\sub{Why the second equation must wait}
Take three positions $(a_i,b_i)\in\mathbf F_2^2$ and a fourth bit $z$. Define $H$ by
\[
             f=a_1+a_2+a_3=0,\qquad
             g=b_1+b_2+b_3+z=0 .
\]
The pair closure is the full product. Each individual equation cuts it with index two, so $d=1$. Of the three nonzero linear combinations only $f$ omits any position. Every proper test therefore sees at most $f$, while the full test has index four. After imposing $f$ on the first triple the full test has index two. Thus $t=2$ even with every coordinate set available.

\sub{Why using all eligible tests is optimal}
Let $T(X)$ be their intersection in $X$, with empty intersection $X$. The crucial restriction property in the pair interval is that an eligible cut on $X$ either contains $U$ or cuts $U$ maximally whenever $H\le U\le X$. In the faithful affine action associated to the cut, $H$ supplies the whole point stabilizer. The image of $U$ therefore either equals that stabilizer or fills the primitive group. These two possibilities give the restriction property.
\key{Consequently $T(U)\le T(X)$. Induction puts $T^j(P)$ inside every state attainable in $j$ rounds. The iteration stops above $H$ exactly when some $U>H$ in the interval admits no eligible cut.}

\foot{\textbf{Volume II}\enspace \bk{72}{Theorem 17.7}, its \bk{73}{restriction argument} and \bk{75}{Theorem 17.9}. In the example, forbidding the first triple leaves no eligible first move.}

\head{nine}{Why can nine positions be necessary?}{07\quad SIMULTANEOUS DEPTHS}
Allow all coordinate sets. Fix a tuple of finite metabelian groups, meaning that each derived subgroup is abelian. Assume that on every triple of positions, every subdirect subgroup can be recovered from its pair closure in finitely many primitive coordinate rounds.

This condition excludes the first three groups on \atp{rounds}. On those groups alone, the sum-zero relation in $\mathbf F_2^2$ has full pair closure and index four. The only informative test uses the whole triple, so no primitive coordinate round can begin.

\sub{The exact local bounds}
If some subdirect relation realizes a nonzero pair $(d,t)$, one can realize that pair on a subtuple of at most the indicated size.
\[
\begin{array}{c|ccccc}
(d,t)&(1,1)&(1,2)&(1,3)&(2,2)&(2,3)\\\hline
\text{positions}&3&5&5&4&9
\end{array}
\]
Each bound is sharp. The full product gives $(0,0)$, exhausting the possibilities. Extending by free positions preserves both depths. Projecting a given witness may erase the obstruction completely. For instance, one equation summing five bits to zero gives $(1,1)$ and every proper projection is full.

\sub{Where the sum of two bounds enters}
After conjugation the subgroup splits as $H=V\rtimes D$, where an abelian translation group $V$ carries an action of a nilpotent group $D$. The proof isolates a five-position cause of the third coordinate round. A second unrestricted round can come from the same type of simple translation module, another type or the acting group $D$. At most four further positions suffice. At shared positions the chosen operators must act consistently on both sets of equations.

\key{For sharpness, five groups involving only primes $2,3$ supply $(1,3)$ and four involving $5,11$ supply $(2,2)$. Every subgroup splits across the blocks by taking powers. A maximal cut changes one block, and schedules run in parallel. Each depth is therefore a maximum. Only the full first block can force $t=3$, and only the full second can force $d=2$.}

\foot{\textbf{Volume II}\enspace \bk{96}{Proposition 17.20}, \bk{123}{Theorem 17.36}, \bk{124}{sharpness construction} and \bk{125}{Corollary 17.37}.}

\head{capacity}{Which actions survive larger tests?}{08\quad CAPACITY}
For a subdirect subgroup $H$ of a product of $m>k$ finite groups, put $P=H^{[k]}$. Even when $H$ is not normal in $P$, the group $P$ acts on the left cosets of $H$. Removing the kernel gives a faithful action of $Q$ on $Q/L$, where
\[
 B=\bigcap_{g\in P}gHg^{-1},\qquad Q=P/B,\qquad L=H/B .
\]
Fix a nontrivial finite $Q$ and a subgroup $L$ with trivial core. May this action occur for a subdirect $H$ if the number and choice of finite factors are free?

\sub{A covering number inside the group}
A normal supplement is a normal subgroup $N$ of $Q$ with $NL=Q$. Let $\mathcal M$ be the inclusion-minimal such subgroups. For a nonempty list of members, multiply the left-nested commutator subgroups over all orderings. Call $S\subseteq\mathcal M$ persistent if this product is nontrivial for every nonempty list drawn from $S$, allowing repetitions. It suffices to check one list with $1+\lfloor\log_2|Q|\rfloor$ copies of each member of $S$. In a surviving bracket each strict drop at least halves the order. Every type must therefore have a step $[U,N]=U\ne1$ that can be repeated indefinitely. By normality, deleting surplus entries can only enlarge the resulting bracket subgroup.

Write $\rho(Q,L)$ for the fewest persistent sets covering $\mathcal M$, or infinity if none suffice.
\key{For $k\ge2$ the action occurs precisely when $k<\rho(Q,L)$. The capacity is infinite exactly when $F(Q)L=Q$, where $F(Q)$ is the largest nilpotent normal subgroup.}

\sub{Why persistence limits the order}
For each $k$-set $J$, we have $\pi_JP=\pi_JH$, so $P=H\ker(\pi_J|_P)$. The kernel image in $Q$ therefore contains a label in $\mathcal M$. A bracket of labels lies in the kernel image for the union of their tests. If tests labelled in a persistent set covered all positions, their bracket would be trivial. Thus they miss a common position. If $k$ persistent sets covered $\mathcal M$, one $k$-set could contain a missed position from each, contradicting its own label.

\sub{Why infinity means transitivity}
For a singleton $\{N\}$ the brackets are the lower central series of $N$. Thus a singleton fails persistence precisely for nilpotent $N$. Such a member lies in $F(Q)$ and acts transitively. Conversely a transitive $F(Q)$ contains a minimal normal supplement of $L$. If every singleton persists, they already give a finite cover.

\foot{\textbf{Volume III}\enspace \bk{241}{Theorem 22.1} gives the fixed-family criterion. See \bk{242}{Lemma 22.2 and Theorem 22.3} and the \bk{243}{construction using bounded lists with nontrivial commutators}.}

\head{blockers}{How many coordinates does an action need?}{09\quad BLOCKERS}
Let $r\ge2$ and let $\mathbf F_2^r$ act by independent sign changes on $V=\mathbf F_3^r$. Take
\[
 Q=V\rtimes\mathbf F_2^r,\qquad
 L=\{u\in\mathbf F_2^r:\textstyle\sum_j u_j=0\}
\]
inside the complement. A normal subgroup inside $L$ centralizes $V$, hence is trivial. The degree is $2\cdot3^r$. Every normal supplement contains $V$ since its quotient is an image of $L$. Minimal supplements are therefore $N_u=V\rtimes\langle u\rangle$ for odd-weight sign vectors $u$.

\sub{Computing the capacity}
Write $V_J$ for the translation space supported on $J$. Commuting with a sign change generates the entire affected line, giving
\[
 [N_u,N_v]=V_{\operatorname{supp}u\,\cup\,\operatorname{supp}v},
 \qquad [V_J,N_w]=V_{J\cap\operatorname{supp}w}.
\]
With each sign repeated at least twice, a line survives precisely when every sign changes it. Thus the persistent sets have a common active coordinate. The $r$ resulting families cover all signs and none contains two distinct unit vectors. Hence $\rho=r$.

\sub{A sharp count when $r=k+1$}
A \emph{blocker} is a nonempty set contained in no test. For a family covering every pair, this action occurs exactly when there are $r$ blockers such that every test misses at least one of them entirely. For uniform tests of size $k\ge2$, each blocker needs at least $k+1$ positions. In that setting the complements of the blockers must cover every $k$-set. Conversely, a cover by $r$ sets of size $m-k-1$ on $m$ positions supplies the required blockers by taking complements.

If two of the $k+1$ blockers intersect, one point there and one from each remaining blocker meet all of them in at most $k$ choices. This contradicts the criterion. Conversely $k+1$ disjoint sets of size $k+1$ work.
\key{For $r=4$ the degree is $162$. The largest possible test order is three, and at that order the minimum number of coordinates is sixteen.}

\foot{\textbf{Volume III}\enspace \bk{243}{Theorem 22.6} and \bk{244}{Corollary 22.7}. Prescribing only the induced action on the orbits of $F(Q)$ gives a different degree problem in \bk{424}{Theorem 30.24}.}

\head{branches}{How can a relation gain a second branch?}{10\quad FINITE EXTENSIONS}
Take $F=\mathbf Q$ and observe three fields inside $L=\mathbf Q(\sqrt5,\sqrt7)$,
\[
       L_1=F(\sqrt5),\quad L_2=F(\sqrt7),\quad L_3=F(\sqrt{35}).
\]
Any two generate $L$. Their tensor product over $F$ also has dimension four, so multiplication gives an isomorphism. No pair imposes an equation in the tensor product of all three over $F$. Yet adjoining the third root as an independent symbol gives
\[
       L[z]/(z^2-35)\ \simeq\ L\times L .
\]
The product of the first two roots can equal $z$ or $-z$. The desired multiplication map selects just one factor. Of eight possible assignments of signs, four respect the product and all eight pass every pair test.

\sub{Counting the two sources of extra dimension}
In general let intermediate fields $L_i$ generate a finite extension $L/F$. Write $L_J$ for their compositum on $J$. Take tensor products over $F$ and set
\[
 A_J=\bigotimes_{i\in J} L_i,\quad A=A_{[m]},\qquad
 B_k=A\Big/\sum_{1\le |J|\le k} A\ker(A_J\to L_J).
\]
An $F$-map $B_k\to\overline F$ amounts to a tuple of embeddings passing the separate tests on at most $k$ positions. Indeed, each embedding of $L_J$ extends to $L$. Write $S$ for the relation of restrictions of embeddings of $L$.

Multiplication singles out one local factor $B_k^\circ$ of the Artinian algebra $B_k$, with residue field $L$. Write $\lambda_k$ for its module length and $B_k^{\rm ext}$ for the product of the other factors.
\[
 \dim_F B_k-[L:F]=[L:F](\lambda_k-1)+\dim_F B_k^{\rm ext}.
\]
Each composition factor of $B_k^\circ$ contributes $[L:F]$. The last term vanishes exactly when $S^{[k]}=S$. In the example it accounts for the entire excess of four.

\sub{Looking at a single branch}
Here the product decomposition is already defined over $F$. The equation $z-\sqrt{35}=0$ holds identically in one and is invertible in the other. Localizing at the desired factor loses all evidence of the second branch. Thus even exact local equations there need a separate global check.

\foot{\textbf{Volume IV}\enspace \bk{526}{Theorem 33.1}. The two terms decrease separately as tests are added. The next example isolates the first term.}

\head{tangent}{What can one geometric point conceal?}{11\quad INFINITESIMAL DIRECTIONS}
Let $K$ be perfect of characteristic $p>0$, $F=K(u,v)$ with independent variables, and $a^p=u$, $b^p=v$. In $L=F(a,b)$ observe
\[
                F(a),\qquad F(b),\qquad F(a+b).
\]
Again any two generators recover the third, and each pair tensor product maps isomorphically to $L$ by dimension. This time every field has a unique embedding over $F$ into $\overline F$. Nevertheless
\[
 B_2=L[z]/(z^p-u-v)\simeq L[\epsilon]/(\epsilon^p),
 \qquad \epsilon=z-a-b .
\]
The kernel of multiplication has dimension $p-1$ over $L$. A map to a field kills $\epsilon$, but the map sending it to $t$ in $L[t]/(t^2)$ detects the missing equation.

\sub{Recovering the linear obstruction}
More generally suppose $F$ is finitely generated over a perfect field $K$. For each intermediate field $M$ put $D(M)=L\otimes_M\Omega_{M/K}$, using K\"ahler differentials. Form
\[
 W_J=\ker\Big(D(F)\oplus\bigoplus_{i\in J}D(L_i)
                         \longrightarrow D(L_J)\Big),\qquad W=W_{[m]}.
\]
Extend by zero on missing positions, retaining the same base summand $D(F)$ throughout. If $\mathfrak m_k$ is the maximal ideal of $B_k^\circ$, the conormal calculation gives
\[
      \mathfrak m_k/\mathfrak m_k^2
         \simeq W\Big/\sum_{1\le |J|\le k}W_J .
\]
In the example $da,db,dz$ contribute the untested dependence $dz-da-db$. The quotient has dimension one for every $p$, even as the length grows.

\key{Recovery requires both $S^{[k]}=S$ and generation of $W$ by the tested $W_J$. Indeed, $\mathfrak m_k=\mathfrak m_k^2$ forces this nilpotent ideal to vanish. The embedding condition eliminates every other factor.}

Write $\kappa_{\rm pt}$ for the first order recovering $S$, and $\kappa_{\rm sch}$ for the first with $B_k=L$. Over any base field $F$, if $h=\dim_L\Omega_{L/F}$, then
\[
 \kappa_{\rm pt}\le\kappa_{\rm sch}\le
 \min\{m,\max(\kappa_{\rm pt},h+1)\}.
\]
Our three fields attain the upper bound with $h=2$ and $\kappa_{\rm pt}=1$.

\foot{\textbf{Volume IV}\enspace \bk{527}{Theorem 33.3}. See the \bk{528}{warning on relative differentials, Theorem 33.5 and Example 33.6} for the general bound and examples of arbitrary exponent.}

\head{cycles}{What survives after ordinary recovery?}{12\quad EQUATIONS ON OVERLAPS}
Suppose the observed equations generate the entire space $W$ of linear equations of a relation over a characteristic-zero field $K$. There can still be several ways to obtain a given equation. Which differences between explanations come from moving an equation across an overlap?

For maximal tests $T_1,\ldots,T_s$, let $W_J$ now mean the equations supported in $J$. In the augmented intersection complex $A_\bullet$ the first terms are
\[
 \bigoplus_{i<j}W_{T_i\cap T_j}\ \xrightarrow{\ d_2\ }\
 \bigoplus_i W_{T_i}\ \xrightarrow{\ d_1\ }\ W .
\]
The last map adds the entries. The preceding map puts a shared equation into two slots with opposite signs. Continue to the left with intersections of three or more tests and alternating boundary maps. Then
\[
           H_0(A)=W/\operatorname{im}d_1,\qquad
           H_1(A)=\ker d_1/\operatorname{im}d_2 .
\]

\sub{Three ways to recover a line}
For the diagonal in $K^4$ take oriented differences $f_{ij}=x_i-x_j$. On the path $12,23,34$ these form a basis of $W$. Closing the square with edge $41$ creates
\[
                 f_{12}+f_{23}+f_{34}+f_{41}=0.
\]
No overlap contains a nonzero equation, so this generates $H_1(A)\simeq K$. Instead use two triples $123$ and $134$. Each supplies two independent equations and together they still span three dimensions. Their one dependency is now a transfer of $f_{13}$ across their common pair. Thus $H_1(A)=0$.

\key{All three families give the same diagonal. The square alone has a dependency that survives every transfer. Counting local equations and subtracting the dimension of their span would give the same answer for the square and the two triples.}

\[
\begin{array}{c|ccc}
 &\dim\ker d_1&\dim\operatorname{im}d_2&\dim H_1(A)\\\hline
 \text{path}&0&0&0\\
 \text{square}&1&0&1\\
 \text{two triples}&1&1&0
\end{array}
\]
\foot{\textbf{Volume V}\enspace \bk{611}{Section 41.2}, \bk{612}{Theorem 41.3 and Corollaries 41.4--41.5}. Over a characteristic-zero field the homology groups determine the extra generators of the coherent linear algebra.}

\head{gluing}{When does a tree remove higher classes?}{13\quad DERIVED GLUING}
Let $\Delta$ contain the tested sets and all their subsets, covering the coordinates. Over a characteristic-zero field $K$, let $B$ be the coordinate ring of the true affine relation and $B_J$ its subalgebra generated by the coordinates in $J$. Write
\[
       \mathcal C_\Delta=\operatorname*{hocolim}_{\varnothing\ne J\in\Delta} B_J .
\]
This homotopy colimit in connective derived commutative $K$-algebras assembles the rings with their inclusions and the identifications along chains of inclusions. Its zeroth homology is the ordinary closure ring. The empty diagram gives $K$. For two downward closed subfamilies,
\[
 \mathcal C_{\Delta_1\cup\Delta_2}\simeq
 \mathcal C_{\Delta_1}\otimes^{\mathbf L}_{\mathcal C_{\Delta_1\cap\Delta_2}}
 \mathcal C_{\Delta_2}.
\]
Every chain belongs to a subfamily containing its largest face. This explains why their intersection supplies precisely the common diagram in the derived tensor product.

\sub{A test for every observation}
A join tree has the maximal tests as nodes. For each coordinate, the nodes containing it must form a connected subtree. Attach children after parents. The overlap of a new simplex with everything already attached is the simplex on its intersection with its parent. If the incoming ring is flat over that separator ring, the derived tensor introduces no positive homology.

\key{A join tree exists exactly when every linear observation has discrete gluing, meaning no positive homology. Equivalently this holds for every affine observation with flat inclusion maps. Discreteness alone allows missing equations in degree zero.}

\sub{The diagonal in four positions again}
Take all four triples. They form the boundary of a tetrahedron. On the diagonal each nonempty face carries the same $K[t]$. The generator diagram gives the chains of this boundary, with a fundamental class in degree two. The resulting algebra has model $K[t,z]$, $|z|=2$, with zero differential. Every power of $z$ survives, despite exact ordinary recovery.

\foot{\textbf{Volume V}\enspace \bk{611}{Theorem 41.1}, \bk{613}{Theorem 41.9}, \bk{614}{Example 41.10} and \bk{617}{Theorems 42.8 and 42.10}. Without flatness the universal criterion for smooth images requires disjoint maximal tests.}

\head{lattice}{Which local counts lift over the integers?}{14\quad AN INTEGRAL OBSTRUCTION}
Return to a finite group $H$. Each of a nonempty finite list of observations gives a quotient $Q_i=H/K_i$ by a normal subgroup. For example, a coordinate projection gives such a quotient upon taking its image. Put
\[
 \Phi:\mathbf Z[H]\longrightarrow F_0=\bigoplus_i\mathbf Z[Q_i],
 \qquad [h]\longmapsto([hK_i])_i .
\]
Write $L=\operatorname{im}\Phi$. Let $L_2$ consist of families agreeing for every pair $i,j$ after passage to $\mathbf Z[H/K_iK_j]$. Clearly $L\subseteq L_2$.

\sub{A rational lift with controlled denominators}
In $\mathbf Q[H]$ the uniform averages $e_i$ over $K_i$ are central idempotents. Their products average over the corresponding product subgroups. For $u\in L_2$ choose integral lifts $b_i$ of its entries. Pair agreement says $(b_i-b_j)e_ie_j=0$. Set
\[
 b=\sum_i b_i e_i\prod_{\ell<i}(1-e_\ell).
\]
On multiplying by $e_j$ we can replace every $b_i$ by $b_j$. The remaining sum telescopes to $1-\prod_i(1-e_i)$, giving $be_j=b_je_j$. Thus $b$ lifts $u$. All denominators divide $|K_1\cdots K_s|$ for $s$ observations.

\key{The finite additive group $\Omega=L_2/L$ measures the integral obstruction. A compatible $u$ lifts modulo $m$ exactly when $u+L\in m\Omega$. Indeed $L_2$ is a kernel of maps to free abelian groups, so $mF_0\cap L_2=mL_2$.}

In particular, independent solutions for every prime-power modulus suffice for an integral lift. For each prime dividing $|\Omega|$, take a power large enough to kill the corresponding primary subgroup. Divisibility of the class by that power forces its component there to vanish.

\sub{Which classes come from points?}
For point masses, pair agreement means the two specified cosets meet. A tuple passing every pair therefore has a class in $\Omega$. Even a nonzero $\Omega$ can leave forbidden tuples of class zero. Four coordinates suffice for this phenomenon among finite subdirect groups with singleton observations, and fewer cannot.

\foot{\textbf{Volume VI}\enspace \bk{808}{Theorem 122.1} and \bk{831}{Theorem 131.5}. The four-coordinate example has nilpotency class two and exponent eight. Its integral singleton closure has twice as many elements as $H$.}

\head{orders}{How large must a joint test be?}{15\quad NILPOTENCY CLASS}
For a finite subdirect subgroup $H\le\prod_iG_i$, use one element of $\mathbf Z[H]$ to match the proposed tuple's point masses on every set of at most $m$ positions. Write $T_m(H)$ for the accepted tuples. Let $w(c)$ be the least positive $m$ forcing $T_m(H)=H$ whenever $H$ has nilpotency class at most $c$, with no length bound. Write $w_p(c)$ for the same question restricted to $p$-groups.

\[
 w_p(c)=p^{\lfloor\log_p c\rfloor},\qquad
 w(c)=\max_{p\ {\rm prime}}w_p(c).
\]
\[
\begin{array}{c|rrrrrrrrr}
 c& 8&9&10&11&12&13&14&15&16\\ \hline
 w(c)&8&9&9&11&11&13&13&13&16\\
 w_2(c)&8&8&8&8&8&8&8&8&16\\
 w_3(c)&3&9&9&9&9&9&9&9&9
\end{array}
\]

\sub{What the bound measures}
Here $\gamma_1(H)=H$ and $\gamma_{i+1}(H)=[\gamma_i(H),H]$. Class at most $c$ means $\gamma_{c+1}(H)=1$. For $c=1$, summing each marginal against its own group elements recovers the candidate as an integral combination of rows of $H$. This additive argument stops at the abelianization for general $c$.

\sub{Reducing point separation to an additive claim}
Suppose $x\in T_m(H)\setminus H$ with witness $u$. Put $T=\langle H,x\rangle$. Each $G_i$ is a quotient of $H$, so $T$ also has class at most $c$. The formal difference
\[
                    \lambda=[x]-u\in\mathbf Z[T]
\]
has zero marginals through order $m$. If its weighted sum in the abelianization $T/[T,T]$ vanishes, then $x\in H[T,T]$. But some maximal subgroup of $T$ contains $H$, and every maximal subgroup of a finite nilpotent group contains $[T,T]$. It would contain $x$ and hence all of $T$, a contradiction.

The multiplier on \atp{multiplier} guarantees this vanishing at the stated threshold. The reverse direction needs examples at every prime power. For $n=p^j$, $j\ge1$, there are $H\triangleleft T$ of index $p$ with $H$ of class exactly $n$ and all of $T$ accepted at order $n-1$.

\foot{\textbf{Volume VI}\enspace \bk{893}{Theorem 168.1} and its \bk{902}{upper-bound proof}. The lower construction starts with \bk{882}{Theorem 149.1}.}

\head{masks}{How do equal counts hide a whole coset?}{16\quad PRIME-POWER LOWER BOUNDS}
Fix $n=p^j$ with $j\ge1$. Start with two lists of inputs in $\mathbf F_q^N$, where $q=2$ for odd $p$ and $q=3$ for $p=2$. In list $i$ the entries sum to $i$, for $i=0,1$. Each list has $q^{N-1}$ members. Choose
\[
                   1/n<\delta<1/(n-1).
\]
An observation reads at most $\binom n2$ sites, then a linear form on other sites chosen according to these readings. Include all such observations using at most $\lfloor\delta N\rfloor$ sites on each branch. Even when the sites depend on the outcome, any $n-1$ prescribed outcomes leave a site unused. Increasing its value by one bijects the two lists subject to these outcomes.

\sub{Encoding the two lists in a group}
The construction encodes inputs as generators of a finite $p$-group $T$ in a product, one coordinate per observation. For output $y$ take a basis vector $e_y$ over $\mathbf F_p$ for odd $p$, or $\mathbf F_4$ for $p=2$. Use $1+e_y$ in the tensor algebra truncated after degree $n$. Commuting elements starting at positive degrees $r,s$ pushes the first possible term to degree $r+s$, giving class at most $n$. The difficult assertion is that a character $T\to\mathbf F_p$ separates the two lists, taking constant values zero and one after rescaling. The proof for sufficiently large multiples $N$ of $n$ uses the action of translations on partitions of $p^j$ slots. Along a complete flag of subspaces of $\mathbf F_p^j$, the $j$ successive splittings give a nonzero iterated connecting class.

\sub{Why an integer witness follows}
Put $H$ equal to the kernel and choose $x$ from the second list. Each coordinate value of $x$ occurs in the projection of $H$ by the matching counts. Since $H$ and $x$ generate $T$, this makes $H$ subdirect in the coordinate images of $T$. The two formal sums have form $b_0,b[x]$ for $b_0,b\in\mathbf Z[H]$. Their tested marginals agree. As $b$ has total mass prime to $p$, it is invertible over $\mathbf Z_{(p)}[H]$ by nilpotence of the augmentation ideal modulo $p$. Hence $b^{-1}b_0$ witnesses $x$ with denominators prime to $p$.

This rational lift implies pair agreement between the quotient reports. Averaging as on \atp{lattice} gives another witness with only powers of $p$ in its denominators. Clearing both and using B\'ezout gives an integral witness. Multiplying witnesses now reaches every coset of $H$.

\foot{\textbf{Volume VI}\enspace \bk{875}{Lemmas 145.1--145.2}, \bk{876}{clearing denominators}, \bk{891}{Proposition 151.5} and the \bk{892}{completion of Theorem 149.1}.}

\head{multiplier}{What survives in the abelianization?}{17\quad THE LEAST MULTIPLIER}
Let $\lambda$ be an integer family on a finite nilpotent subdirect group $T$ of class at most $c$. Suppose all its marginals through order $m$ are zero, $1\le m\le c$. In additive notation put
\[
 \beta_T(\lambda)=\sum_{t\in T}\lambda_t\bar t\in T/[T,T],
 \qquad \ell_r=\operatorname{lcm}(1,\ldots,r).
\]
The least positive integer killing every such sum is
\[
               b^*(c,m)=\ell_c/\ell_m
               =\prod_{\substack{m<p^j\le c\\p\ {\rm prime},\,j\ge1}}p .
\]

\sub{Where each factor enters}
For a finite array, form words on the row labels. In each column replace each label by the letter naming its entry. Let $K_d$ consist of exponent vectors of words becoming trivial in every column's free nilpotent group of class $d$. At class one, exponent sums vanish in each column exactly when the singleton marginals vanish. More generally the starting lemma puts every family of zero marginals through order $m$ in $K_m$. The key is that ordered coordinates of a row in the generated nilpotent group are polynomials of degree at most $m$ in entries drawn from individual columns. Each monomial depends on at most $m$ columns, so its weighted sum vanishes. A word with exponent vector $\lambda$ therefore maps into the commutator subgroup. Lift the inverse of its image to a product of commutators and multiply by this lift. The image becomes trivial and the exponents stay unchanged. For $d\ge2$ the correction theorem gives
\[
 K_{d-1}=K_d\quad(d\text{ not a prime power}),\qquad
 pK_{d-1}\subseteq K_d\quad(d=p^j,\ j\ge1).
\]
Iterate to $c$, then evaluate column letters in the actual coordinate groups. The corrected word is trivial, so its exponent vector gives zero in the abelianization. For a $p$-group every factor other than $p$ acts invertibly. This proves the vanishing used on \atp{orders}.

\sub{The force of sharpness}
For $m=3$ and $c=9$ the successive contributions at $4,5,7,8,9$ give $2\cdot5\cdot7\cdot2\cdot3=420$. Separate examples of orders two, three, five and seven would force only $210$. The sharpness theorem realizes an element of order $420$ with one family. The same family attains the corresponding orders on every intermediate coordinatewise class quotient.

\foot{\textbf{Volumes VI and VII}\enspace \bk{893}{Lemma 168.2} and its \bk{894}{proof}, \bk{901}{Theorem 170.4}, \bk{902}{Theorem 171.1} and \bk{1126}{Theorem 270.1}.}

\head{words}{Can one word decide every length?}{18\quad A FIXED GROUP}
Fix a finite $p$-group $P$ and let $w(P)$ denote the least order of joint integer tests recovering every subgroup of every power of $P$. A word in $p$ variables gives a function $P^p\to P$. Call it normalized if it returns the input on each coordinate axis, where all other entries are the identity.

\key{Assume the class of $P$ is less than $p^2$. If a normalized $p$-variable word function is invariant under cyclic rotation, then $w(P)=1$. If none exists, then $w(P)=p$. Both answers persist when only subdirect subgroups are tested.}

This is a finite test. In the group of all functions $P^p\to P$ under pointwise multiplication take the subgroup generated by the projections. It consists exactly of word functions. Test the fixed subgroup under rotation for an element whose restriction to the first axis is the identity map.

\sub{Why symmetry gives singleton recovery}
A cyclically invariant normalized word of arity $p$ yields normalized symmetric words in every arity. The proof first composes words along a rooted tree to obtain invariance under a Sylow $p$-subgroup of the symmetric group, then improves symmetry through successive central quotients.

Given a signed singleton witness on $H\le P^n$ for $x$, place the positive rows on one list and the negative rows together with $x$ on another, repeating rows according to multiplicity. Each column has identical multisets. Apply the symmetric word of this length. Both lists give the same element of $H$. With the other arguments fixed in $H$, the word is bijective in $x$ on both $P^n$ and $H$. Indeed a change by $z\in\gamma_i$ changes the result by $z$ modulo $\gamma_{i+1}$ in the lower central series. Thus $x\in H$.

\sub{A quaternion calculation}
In $Q_8$ every binary word collects to $x^r y^s[x,y]^t$. Normalization forces $r,s\equiv1\bmod4$. At $i,j$, swapping the inputs negates $ij$ and preserves $[i,j]=-1$. Hence no normalized word is symmetric and $w(Q_8)=2$.

\foot{\textbf{Volume VII}\enspace \bk{1546}{Corollary 336.3}, \bk{1563}{Theorem 344.1 and Proposition 344.2}. For arbitrary finite groups the width over all subgroups reduces to Sylow subgroups by \bk{1532}{Theorem 326.2} and \bk{1545}{Section 336}.}

\head{precision}{What does one more digit recover?}{19\quad FINITE PRECISION}
Consider all choices of $n$ finite abelian coordinate groups of exponent dividing $p^e$, where $p$ is prime and $e\ge1$. Use one common coefficient vector over $\mathbf Z/p^b\mathbf Z$, $b\ge1$. For any downward closed design containing all singletons there is one extremal relation
\[
 A=\mathbf Z/p^e\mathbf Z,\qquad
 H_0=\{x\in A^n:\textstyle\sum_i x_i=0\}.
\]
Exactness for $H_0$ is equivalent to exactness for every subgroup in this class.

\sub{Proof by a separating character}
Suppose $x$ is admitted outside a subgroup $H\le G=\prod_i G_i$. Choose $\chi:G/H\to A$ nonzero on $x+H$. Such a map exists by decomposing the quotient into cyclic factors, projecting to one where the class is nonzero and embedding it in $A$. Compose the coordinate inclusions with the quotient and $\chi$ to get maps $f_i:G_i\to A$. They satisfy
\[
       \sum_i f_i(h_i)=0\quad(h\in H),\qquad
       \sum_i f_i(x_i)\ne0 .
\]
Pushing the coefficients forward along the $f_i$ preserves every tested point mass. This produces a forbidden point admitted for $H_0$.

\sub{When all small tests are allowed}
At order $a\ge1$, if $n>2a$, precisely the sums in $p^{b+\lfloor\log_p a\rfloor}A$ pass for $H_0$. If $n\le2a$, only zero passes. Indeed split the coordinates into two blocks of size at most $a$. The first block sum and the negative second block sum agree on every row of $H_0$. Pushing the common witness through these two maps gives identical point masses, forcing agreement on the proposed tuple as well. Hence the least universal order is
\[
            \min\{\lceil n/2\rceil,\ p^{\max(e-b,0)}\}.
\]
Take nine positions of exponent dividing $27$. Modulo three the order is five. Modulo nine it falls to three, and modulo $27$ to one. At order two the first two precisions admit respectively the multiples of three and nine as sums. At order three each gains one further factor of three.

\foot{\textbf{Volume VIII}\enspace \bk{1606}{Theorem 364.1}, \bk{1607}{the polynomial extension theorem}, \bk{1608}{the common lift} and \bk{1609}{Theorem 366.2}.}

\head{designs}{How few maximal tests can suffice?}{20\quad COVERING RESTRICTIONS}
Keep the exponent bound $p^e$ and coefficients modulo $p^b$. Let the number of coordinates vary. Require a downward closed design containing all singletons in which no $t$ tests cover the coordinates, for a fixed $t\ge2$. A containing test already supplies every smaller marginal, so we count only maximal tests.

\sub{An extremal design from subsets}
Label $q>t$ tests by $1,\ldots,q$. Use the $t$-subsets $S$ of these labels as coordinates. Test $F_i$ reads precisely those $S$ avoiding $i$. Any $t$ of these tests miss their own label set, and any $t+1$ cover.

For another admissible design with $q$ maximal tests $F'_i$, choose for each $S$ one coordinate missed by all $F'_i$ with $i\in S$. Send the value at $S$ there, adding values on collisions. Total sums are unchanged. Each target report on $F'_i$ depends only on the source report on $F_i$. Thus an undetected sum for the subset design survives in every competing design by pushing the witness forward.

\sub{The sharp arithmetic threshold}
For the subset design put $a=\lfloor(q-2)/(t-1)\rfloor$. In the polynomial calculation, set every variable indexed by a position containing $i$ to $z$, leaving the others free. A homogeneous polynomial of degree $d$ restricting to $z^d$ under every such substitution provides a witness. Read its monomial exponents as assignments of total $d$. Coefficient comparison gives point mass at zero on every $F_i$. Reduce the assignments $y$ modulo $p^e$. For any $x$ of sum $d$, the map $y\mapsto x-y$ sends them into $H_0$ and gives a witness for $x$.

The exact result gives $p^{b+\lfloor\log_p a\rfloor}A$ as the admitted sums for the cyclic relation on \atp{precision}. Requiring this subgroup to vanish gives
\[
                  q_{\min}=2+(t-1)p^{\max(e-b,0)}.
\]
For $t=3$, $p=3$, $e=3$ and $b=2$, eight tests suffice. The construction uses $\binom83=56$ positions, each test reading $\binom73=35$. Seven tests cannot work at any length.

\key{The shortest realization is a separate problem. Fix a design with no two-test cover. Let $k_b$ be the largest $e$ giving universal recovery for finite abelian groups of exponent dividing $p^e$ with coefficients modulo $p^b$. For any $L\ge1$ some such design has exactly $L$ decreases in $k_b-b$ as $b$ increases.}

\foot{\textbf{Volume VIII}\enspace \bk{1624}{Theorems 371.1--371.2} and the \bk{1625}{extremality proof}. For fixed designs see \bk{1639}{Theorem 377.1}. The coordinate minimization problem begins in \bk{1644}{Chapter VIII.4}.}

\head{frontier}{What would a smallest failure look like?}{21\quad OPEN QUESTIONS}
A test can miss a point because the observer sees too few coordinates or because the coefficients are known to too little precision. Even a complete formula for the necessary order of a test leaves the size of a smallest example undetermined.

\sub{An obstruction of small order can hide very deep}
Repeat the construction of \atp{six} in $n=p^a+1$ positions for a prime $p$ and $a\ge2$. Take $x$ of weight $h=p^{a-1}$. The singleton equations now reduce to $p^a s=p^{a-1}$. Modulo $p^b$ they have a solution for $b<a$ and none for $b\ge a$. Yet the class of the right side in $\mathbb Z/p^a\mathbb Z$ has order just $p$.

\key{Multiplication by $p$ kills the obstruction. Detecting it by reduction can require arbitrarily high precision. The group case imposes further restrictions on which observations and witnesses can occur.}

\sub{How many rows must a witness use?}
For finite subdirect $3$-groups of class at most three, minimize the number of nonzero coefficients in an integral witness for a point outside the subgroup passing the joint pair test. \bk{962}{Theorem 184.1} gives an example with $32$ coefficients $+1$ and $31$ coefficients $-1$. Their sum is one. The construction must also cancel in every nontarget pair fibre.

The reported lower bound of $22$ in \bk{1021}{Corollary 202.3} is conditional on finite exclusions, including searches in Sections 197 and 201. Reproducing these exclusions would justify the lower bound. Deciding whether $22$ is attainable would still require a construction or a further exclusion.

\sub{How many positions must a test family allow?}
The nine-position result on \atp{nine} uses unrestricted coordinate sets. With a prescribed family, a reduced test may be forbidden, or may have no allowed extension. Which families preserve a uniform bound for attaining both depths at once?

\foot{\textbf{Volumes VI and VIII}\enspace See the \bk{805}{computational qualifications}, \bk{1669}{Question 49.3} and \ov{13}{remaining problems}. These questions describe the scope of this edition.}

\head{atlas}{Where to find the proofs}{22\quad SOURCE GUIDE}
The first column opens the individual volume. The third column links selected results in the \bk{1}{collected edition}. The final column returns to the corresponding discussion here. Result numbers refer to web edition w001. If a link opens at the first page, search the PDF for the result number.

\begingroup\smalltab\renewcommand{\arraystretch}{1.41}
\begin{tabularx}{\linewidth}{@{}lY>{\raggedright\arraybackslash}p{.252\linewidth}>{\raggedright\arraybackslash}p{.129\linewidth}@{}}
\toprule
\textbf{Vol.}&\textbf{Title}&\textbf{Selected results}&\textbf{Survey pp.}\\\midrule
\vol{01}{3}{I}&Foundations of compatibility&\bk{17}{1.4}, \bk{27}{3.1}, \bk{31}{4.1}&\pg{rules}{3}--\pg{powers}{6}\\
\vol{02}{3}{II}&Higher obstructions and realization&\bk{72}{17.7}, \bk{123}{17.36}&\pg{rounds}{7}--\pg{nine}{8}\\
\vol{03}{3}{III}&Capacity, stabilizers and topology&\bk{241}{22.1}, \bk{243}{22.6}&\pg{capacity}{9}--\pg{blockers}{10}\\
\vol{04}{3}{IV}&Arithmetic and geometric compatibility&\bk{526}{33.1}, \bk{527}{33.3}&\pg{branches}{11}--\pg{tangent}{12}\\
\vol{05}{3}{V}&Homology and derived compatibility&\bk{612}{41.3}, \bk{613}{41.9}&\pg{cycles}{13}--\pg{gluing}{14}\\
\vol{06}{3}{VI}&Integral witnesses and optimal orders&\bk{808}{122.1}, \bk{893}{168.1}, \bk{962}{184.1}, \bk{1021}{202.3}&\pg{lattice}{15}--\pg{multiplier}{18}, \pg{frontier}{22}\\
\vol{07}{3}{VII}&Lifting, words and finite groups&\bk{1126}{270.1}, \bk{1563}{344.1}&\pg{multiplier}{18}--\pg{words}{19}\\
\vol{08}{3}{VIII}&Test designs, precision and open problems&\bk{1606}{364.1}, \bk{1624}{371.1}, \bk{1669}{49.3}&\pg{precision}{20}--\pg{frontier}{22}\\
\bottomrule
\end{tabularx}\par\endgroup
\sub{Three ways to revisit the opening example}
\textbf{Change the source.} Compare the arbitrary rows on \atp{six} with the linear parity example on \atp{dual}. When the rows form a subgroup, one can vary the test order while keeping the class of groups fixed. The proof of the upper bound on \atp{orders} and its converse use different arguments.

\textbf{Change the observation.} The \bk{1669}{torus problem in Question 49.2} asks what survives when the observer sees counts over extensions of a finite field. Even determining numerical invariants of projections may leave their dependence on the labelled supports unresolved.

\textbf{Change the cost.} At order two, distinguish the number of coordinates in the ambient product from the number of rows carrying nonzero coefficients. The first measures the length of a counterexample and the second the support of its witness. For the former see \bk{1668}{Section 141.1}. For the latter return to \atp{frontier}.

\foot{\textbf{Navigation}\enspace For shorter introductions see the \ov{3}{worked example in the theory overview} and the \gd{2}{four reading paths}. A result number is a more reliable locator than a page number when moving between the collected PDF and an individual volume.}

\head{references}{Related work and references}{23\quad LITERATURE AND SCOPE}
\sub{From compatible reports to one integral witness}
\textbf{Joins.} In an acyclic database scheme, pairwise consistent tables admit a common extension \cite{Join}. For an existing source, exactness asks whether their join recovers precisely its rows. The two questions already differ for the singleton tables on \atp{start}.

\textbf{Marginals.} Consistent measures \cite{Vor} and global sections in contextuality \cite{AB} lead to related extension problems. For the point masses on \atp{six}, positivity forces a common row. Allowing signed weights brings cancellation and divisibility into the problem.

\textbf{Subdirect products.} Mayr and Ru\v skuc \cite{MR} study finite generation and presentation. On \atp{powers} all groups are finite. The quantity we seek to bound independently of the number of factors is the arity of the projections needed for recovery.

\textbf{Linear consistency.} Integer equations serve as relaxations for group constraints \cite{BG}. Here the nilpotency class bounds how many coordinates must be observed jointly to force membership. A different minimum on \atp{frontier} counts rows with nonzero coefficients.

\sub{References}
\begingroup\fontsize{10.2}{12.45}\selectfont
\renewcommand{\section}[2]{}
\endgroup
\foot{\textbf{Preparation and scope}\enspace OpenAI ChatGPT assisted with the exposition, examples, proof sketches, literature checks and \LaTeX{} source. The five-bit example was checked on all 32 records. The finite exclusions needed for \bk{1021}{Corollary 202.3} were not independently reproduced. The lower bound on \atp{frontier} remains conditional.}
\label{lastpage}

\begin{thebibliography}{9}\raggedright
\setlength{\itemsep}{3.5pt}\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}
\bibitem{Book} Y.~Li, \href{\site}{\emph{Compatibility Theory of Mathematical Structures}}. Volumes I--VIII, web edition w001 (v148), 2 January 2027. \bk{1}{Collected edition}, \ov{1}{theory overview} and \gd{1}{reading guide}.\par\href{\site}{\sffamily https://liyc-math.github.io/compatibility.html?edition=r000001-8f03010a9546}
\bibitem{Join} C.~Beeri, R.~Fagin, D.~Maier and M.~Yannakakis, \href{https://doi.org/10.1145/2402.322389}{\emph{On the desirability of acyclic database schemes}}, J. ACM \textbf{30} (1983), 479--513.
\bibitem{Vor} N.~N. Vorob'ev, \href{https://doi.org/10.1137/1107014}{\emph{Consistent families of measures and their extensions}}, Theory Probab. Appl. \textbf{7} (1962), 147--163.
\bibitem{AB} S.~Abramsky and A.~Brandenburger, \href{https://doi.org/10.1088/1367-2630/13/11/113036}{\emph{The sheaf-theoretic structure of non-locality and contextuality}}, New J. Phys. \textbf{13} (2011), 113036.
\bibitem{MR} P.~Mayr and N.~Ru\v skuc, \href{https://doi.org/10.1112/jlms.12221}{\emph{Generating subdirect products}}, J. Lond. Math. Soc. (2) \textbf{100} (2019), 404--424.
\bibitem{BG} C.~Berkholz and M.~Grohe, \href{https://doi.org/10.1137/1.9781611974782.21}{\emph{Linear Diophantine equations, group CSPs, and graph isomorphism}}, Proc. 28th ACM--SIAM Symp. Discrete Algorithms (2017), 327--339.
\end{thebibliography}
\end{document}